\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumerate}

\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\begin{document}

\title{The regular octagon is not a Tur\'an body}
\author{D.\,V.~Gorbachev}
\address{Lomonosov Moscow State University}
\email{dvgmail@mail.ru}
\date{}


\begin{abstract}
Let $P$ be a regular octagon centered at the origin.
We prove that
$\sup_f\int_{\mathbb{R}^2}f>|P|/4$,
where the supremum is taken over all continuous positive definite
functions $f$ with $\operatorname{supp} f\subset P$ and $f(0)=1$.
This disproves the conjecture that for every convex body
$K=-K\subset\mathbb{R}^d$ the corresponding supremum equals $2^{-d}|K|$.
A nonnegative admissible function giving a counterexample is constructed
by perturbing the self-convolution of the indicator function of $P/2$.
\end{abstract}

\maketitle

\section{Introduction}

For a convex body $K=-K$ in $\mathbb{R}^d$, the Tur\'an constant is defined by
\[
\mathcal{T}(K)=\sup_f\int_{\mathbb{R}^d}f(x)\,dx,
\]
where the supremum is taken over all continuous positive definite
functions $f$ with $\operatorname{supp} f\subset K$ and $f(0)=1$.
Let $\Omega=K/2$. By the convexity and symmetry of $\Omega$, the function
$\mathbf1_\Omega*\mathbf1_\Omega/|\Omega|$ is admissible. Its integral equals
$|\Omega|$. Hence
\begin{equation}\label{lower}
\mathcal{T}(K)\ge 2^{-d}|K|.
\end{equation}
If equality holds in~\eqref{lower}, then $K$ is called a
\emph{Tur\'an body}.

It is known that Euclidean balls and all origin-symmetric convex
bodies that tile space by translations~\cite{AB,KR} are Tur\'an bodies.
The case of balls was settled by Siegel in 1935;
for other proofs, see~\cite{G,KR,BK}.
It has been conjectured that equality in~\eqref{lower} holds
for every convex body $K=-K$; see~\cite{BK,KR}.
For historical details and further references, see~\cite{KLM},
where the regular octagon is singled out as an open case.%
\footnote{In a recent \href{https://airr.science/papers/ARR-2026-5NDWACFBKS97ES1R/}{preprint}
(11 Dec.~2026), L.~Eriksson reports an upper bound of $0.838449$
for the Tur\'an constant of the regular octagon of inradius~$1$.}

\begin{theorem}
Let
\[
P=\{x\in\mathbb{R}^2\colon |x_1|\le1,\ |x_2|\le1,\ |x_1|+|x_2|\le\sqrt2\}.
\]
Then there exists a continuous positive definite function $f\ge0$
with $\operatorname{supp} f\subset P$, $f(0)=1$, and
$\int_{\mathbb{R}^2}f>|P|/4+10^{-11}$.
\end{theorem}

\subsection*{Outline of the proof}
Let $a=\sqrt2-1$, $\Omega=P/2$, and $m=|\Omega|=2a$. We use the
Fourier transform
\begin{equation}\label{fourier}
\widehat g(\xi)=\int_{\mathbb{R}^2}g(x)e^{-i\langle x,\xi\rangle}\,dx,
\quad A(\xi)=\widehat{\mathbf1_\Omega}(\xi).
\end{equation}
We construct a perturbation $F$ of the self-convolution
$\mathbf1_\Omega*\mathbf1_\Omega$ such that $F\ge0$, $\operatorname{supp} F\subset P$,
$\widehat F\ge0$, and $\widehat F(0)>(m+10^{-11})F(0)$.
It then suffices to set $f=F/F(0)$.

\begin{enumerate}[i.]
\item \textit{An estimate using the vertices of the octagon.}
At the zeros of $A$, the perturbation of $A^2$ must be nonnegative.
We construct $q$ so that at these zeros
$\widehat q(\xi)=A(2\xi)=D(\xi)/|\xi|^2$,
where $D$ is a sum of two squares, see~\eqref{squares}.
Near each side of $P$, the function $q$ is supported in a right angle
with its vertex at the midpoint of the side, see~\eqref{cone}.
We construct a trigonometric minorant $L$ of $D$ with frequencies
in $\operatorname{int} P$ and constant term $m$.

\item \textit{Smoothing.}
We smooth $q$ using a kernel $\psi_\varepsilon$ and replace $|\xi|^{-2}$
by a function $W$ such that $0\le|\xi|^2W\le\widehat\psi_\varepsilon$.
Then at the zeros of $A$ we have $\widehat q\,\widehat\psi_\varepsilon-LW\ge0$.
The constant term of $L$ ensures that the inverse Fourier transform of $LW$
at the origin equals $(m/2\pi)\log(\delta/\varepsilon)$, where $0<\varepsilon<\delta$.

\item \textit{A correction near the sides.}
Using reflections across the lines containing the sides of $P$,
we construct a correction $R$ with $\widehat R\ge0$ such that
$Q=q*\psi_\varepsilon+R$ vanishes outside $P$ and at the origin.

\item \textit{Proof of the theorem.}
We add a term of order $\eta^2$ to $A^2+\eta(\widehat Q-LW)$
to ensure that $\widehat F$ is nonnegative.
We verify that $F\ge0$ and obtain a lower bound for $\widehat F(0)-mF(0)$.
\end{enumerate}

\section{An estimate using the vertices of the octagon}

The vertices of $\Omega$ are $\pm v_j$, $j=1,\ldots,4$, where
\[
v_1=\frac12\,(1,a),\quad v_2=\frac12\,(a,1),\quad
v_3=\frac12\,(-a,1),\quad v_4=\frac12\,(-1,a).
\]
Let $r=|\xi|$, $t_j=\langle v_j,\xi\rangle$, and, for $\xi\ne0$,
let $\xi'=\xi/r=(\xi_1',\xi_2')$. Define the functions
\[
D=(\cos t_1-\cos t_3)^2+(\cos t_2-\cos t_4)^2,\quad
q=\frac14\Bigl(\mathbf1_P-\sum_{v}\mathbf1_{\Omega+v}\Bigr),
\]
where the sum is taken over all eight vertices of $\Omega$.

\begin{lemma}\label{vertices}
For $\xi\ne0$ we have
\begin{equation}\label{squares}
\widehat q(\xi)=A(2\xi)-\frac{A(\xi)}2\sum_{j=1}^4\cos t_j
=\frac{D(\xi)}{r^2}-\frac{A(\xi)}2\sum_{j=1}^4 d_j\cos t_j,
\end{equation}
where
\[
(d_1,d_2,d_3,d_4)=
(\xi_2'(\xi_2'-\xi_1'),\xi_1'(\xi_1'-\xi_2'),
\xi_1'(\xi_1'+\xi_2'),\xi_2'(\xi_1'+\xi_2')).
\]
In particular,
\[
\widehat q\ge \frac{D}{r^2}-\frac{1+\sqrt2}2\,|A|.
\]
\end{lemma}

\begin{proof}
The first equality follows from the definition of $q$. Suppose all $d_j\ne0$.
Applying the divergence theorem in $\Omega$ to the vector field
$i\xi e^{-i\langle x,\xi\rangle}/r^2$ and combining the contributions
from opposite sides, we obtain
\begin{multline*}
\frac{r^2}2 A(\xi)
=\frac{\xi_1'}{\xi_2'}\,(\cos t_4-\cos t_1)
+\frac{\xi_1'+\xi_2'}{\xi_2'-\xi_1'}\,(\cos t_1-\cos t_2)
-\frac{\xi_2'}{\xi_1'}\,(\cos t_2-\cos t_3)\\
+\frac{\xi_1'-\xi_2'}{\xi_1'+\xi_2'}\,(\cos t_3-\cos t_4)
=\sum_{j=1}^4\frac{\cos t_j}{d_j}.
\end{multline*}
Replacing $\xi$ by $2\xi$ and using $\sum_j1/d_j=0$, we obtain
\[
r^2 A(2\xi)=\sum_j \frac{\cos^2 t_j}{d_j}.
\]
For the pairs $(j,k)=(1,3),(2,4)$ we have $d_j+d_k=1$, and hence
\[
\frac{\cos^2 t_j}{d_j}+\frac{\cos^2 t_k}{d_k}
=(\cos t_j-\cos t_k)^2+
d_jd_k\Bigl(\frac{\cos t_j}{d_j}+\frac{\cos t_k}{d_k}\Bigr)^2.
\]
Since $d_1d_3=-d_2d_4$, adding these equalities and factoring the
difference of squares gives
\[
r^2 A(2\xi)-D(\xi)=\frac{r^2}2\,A(\xi)\sum_j(1-d_j)\cos t_j,
\]
which implies~\eqref{squares}. The identity extends to the remaining
directions by continuity. It remains to note that
\[
\sum_j|d_j|=2\max(|\xi_1'|,|\xi_2'|)(|\xi_1'|+|\xi_2'|)
\le1+\sqrt2.\qedhere
\]
\end{proof}

To eliminate the frequencies $\pm2v_j$ of $D$ that lie on the boundary of $P$,
we subtract a squared norm.
For $j=0,\ldots,7$, let
\[
\theta_j=j\pi/4,\quad n_j=(\cos\theta_j,\sin\theta_j),\quad
u_j=(1-a)n_j,\quad U_j=(1,\cos3\theta_j,\sin3\theta_j),
\]
\begin{equation}\label{poly}
L=D-\frac{1+a^2}{16}
\biggl|\sum_{j=0}^7 U_j e^{i\langle u_j,\xi\rangle}\biggr|^2.
\end{equation}
We have $\langle U_j,U_k\rangle=1+\cos(3(\theta_j-\theta_k))$.
When the cyclic distance between the indices is $4$, this inner product
is zero. For distances $1,2$, the lengths of $u_j-u_k$ are
$a\sqrt{1+a^2}$ and $2a$, respectively.
For distance $3$, each frequency $\pm2v_j$ occurs twice in the term
being subtracted (for example, $u_0-u_5=u_1-u_4=2v_1$),
with total coefficient $(1+a^2)(1+1/\sqrt2)/8=1/4$, as in $D$.
The remaining nonzero frequencies of $D$ have length $\sqrt{(1+a^2)/2}$
and negative coefficients. Thus the constant term of $L$ is
$2-(1+a^2)=m$, and the coefficients of its nonzero frequencies
are negative. The lengths of these frequencies lie between
$a\sqrt{1+a^2}$ and $2a$.

\section{Smoothing}

Let $B^2$ denote the closed unit disk. We also write radial functions
as functions of the radius. Let
\[
g(x)=\frac{\sqrt6}{\pi}\,(1-4|x|^2)_+,\quad p=g*g,\quad
\psi(t)=-\frac{p'(t)}{t},\quad \varphi=\widehat\psi.
\]
Differentiating the convolution at $(t,0)$, $t>0$, and setting
$h=\sqrt{1/4-y^2}$, we obtain
\[
\psi(t)=\frac{16}{\pi^2}\int_{-1/2}^{1/2}(2h-t)_+^2(4h+t)\,dy,
\]
since for $t<2h$ we have
\[
\int_{t-h}^h s(h^2-(s-t)^2)\,ds=\frac1{12}\,t(2h-t)^2(4h+t).
\]
We define $\psi$ at the origin by continuity. We have
$\operatorname{supp}\psi\subset B^2$. Since $2h\le1$ and the function
$(1-t)_+^2(1+t/2)$ is decreasing for $t\ge0$, we obtain
\begin{equation}\label{kernel}
0\le\psi(t)\le\psi(0)(1-t)_+^2(1+t/2),\quad
\psi(0)=6/\pi,\quad \|\psi\|_2^2\le\frac{63}{20\pi}<1.01.
\end{equation}

The identity $\nabla p(x)=-x\psi(x)$ implies that
$\varphi'(r)=-r\widehat g(r)^2$. Thus $\varphi$ decreases
from $\int_{\mathbb R^2}\psi=2\pi p(0)=1$ to zero.

Let $\delta=1/6$ and $\varepsilon=1/30000$. Set
$\psi_\varepsilon(x)=\varepsilon^{-2}\psi(x/\varepsilon)$,
$\varphi_u(\xi)=\varphi(u\xi)$, and
\begin{equation}\label{W}
w(x)=\int_\varepsilon^\delta p(x/u)\,\frac{du}u,\quad
W(\xi)=\widehat w(\xi)=\int_\varepsilon^\delta u\widehat g(u\xi)^2\,du
=\frac{\varphi_\varepsilon(\xi)-\varphi_\delta(\xi)}{r^2}.
\end{equation}
The quotient at the origin is defined by continuity.
We have $\operatorname{supp} w\subset\delta B^2$ and
\begin{equation}\label{log}
0\le w(x)\le w(0)=\frac1{2\pi}\log\frac\delta\varepsilon.
\end{equation}

\section{A correction near the sides}

Let $n=n_j$ be the outward unit normal to a side of $P$, and let $\tau$
be a unit vector orthogonal to $n$.
On the line $x=(1-d)n+y\tau$, $0<d<1/10$, only two translates
$\Omega+v$, with $v=(n\pm a\tau)/2$, have nonempty intersections
with the line. In the $y$-coordinate, these are the intervals
$[-a-d,d]$ and $[-d,a+d]$, whose union is the section of $P$.
Hence, almost everywhere,
\begin{equation}\label{cone}
q((1-d)n+y\tau)=-\frac14\,\mathbf1_{\{|y|\le d\}},
\quad |d|<1/10.
\end{equation}
We extend $-4(q*\psi_\varepsilon)$ from the half-plane $\langle x,n\rangle\ge1$
by reflection across its boundary. In coordinates centered at the midpoint
of the side, by~\eqref{cone} we obtain
\[
\gamma_j(sn+y\tau)=-4(q*\psi_\varepsilon)((1+|s|)n+y\tau)
=\int_{|s|+|y-v|\le u}\psi_\varepsilon(u,v)\,du\,dv.
\]
The function $\gamma_j$ is continuous and supported in $\sqrt2\varepsilon B^2$.
Since $\psi$ is radial, we have $\gamma_j(0)=1/4$ and
$\gamma_{j+4}=\gamma_j$ for $j=0,\ldots,3$.
For $u>0$ we have
\[
\int_{|s|+|y-v|\le u}e^{-i(zs+by)}\,ds\,dy
=4e^{-ibv}\,\frac{\cos(bu)-\cos(zu)}{z^2-b^2}.
\]
Integrating over the half-plane $u>0$ with weight $\psi_\varepsilon(u,v)$, we obtain
\[
\widehat\gamma_j(zn+b\tau)
=2\,\frac{\varphi(\sqrt2\varepsilon|b|)
-\varphi(\varepsilon\sqrt{z^2+b^2})}{z^2-b^2}\ge0
\]
by the monotonicity of $\varphi$. When $z^2=b^2$, we use continuity.

Let
\[
R(x)=\frac14\sum_{j=0}^3
\bigl(2\gamma_j(x)+\gamma_j(x-n_j)+\gamma_j(x+n_j)\bigr),
\quad Q=q*\psi_\varepsilon+R.
\]
Then $R\ge0$ and
\[
\widehat R(\xi)=\frac12\sum_{j=0}^3(1+\cos\langle n_j,\xi\rangle)
\widehat\gamma_j(\xi)\ge0.
\]
In the half-plane $\langle x,n_j\rangle\ge1-\varepsilon$ we have
$R(x)=\gamma_j(x-n_j)/4$, since $1/\sqrt2+\sqrt2\varepsilon<1-\varepsilon$.
For $\langle x,n_j\rangle\ge1$, this translate cancels $q*\psi_\varepsilon$.
Moreover, each translate $\Omega+v$ cuts out a sector of angle $3\pi/4$
from the disk $\varepsilon B^2$. Thus
\begin{equation}\label{q-support}
\operatorname{supp} Q\subset P,\quad
Q(0)=\frac14\Bigl(1-8\cdot\frac38\Bigr)+\frac12=0.
\end{equation}

For $x=(1-d)n+y\tau$, $0\le d\le\varepsilon$, it follows from~\eqref{cone} that
\begin{equation}\label{edge-est}
Q(x)=-\frac14\int_{|u-|y-v||\le d}\psi_\varepsilon(u,v)\,du\,dv
\ge-\frac{2d}{\varepsilon}.
\end{equation}
Indeed, for $|v|\le\varepsilon$ the region of integration has area
$4d\varepsilon$, and $\|\psi_\varepsilon\|_\infty<2/\varepsilon^2$.
For $|y|>3\varepsilon$ we have $Q(x)=0$.

\section{Proof of the theorem}

Let $\eta=\varepsilon^2/6$ and define $F$ by
\begin{equation}\label{construction}
\widehat F=A^2+\eta(\widehat Q-LW)+\frac38\,\eta^2\varphi_\varepsilon^2.
\end{equation}
Since $\widehat Q\ge\widehat q\,\varphi_\varepsilon$, by
Lemma~\ref{vertices} and~\eqref{W} we have, for $r>0$,
\[
\widehat Q-LW\ge
\frac{D\varphi_\delta}{r^2}+(D-L)W
-\frac{1+\sqrt2}2|A|\varphi_\varepsilon
\ge-\frac{1+\sqrt2}2\,|A|\varphi_\varepsilon.
\]
This implies $\widehat F\ge0$, since $(1+\sqrt2)^2/16<3/8$.

The inverse Fourier transform $V$ of $LW$ is a linear combination
of translates of $w$. Since $\delta<a\sqrt{1+a^2}$, the properties of $L$
and~\eqref{log} give
\[
\operatorname{supp} V\subset(2a+\delta)B^2\subset(1-\varepsilon)B^2,
\quad V(x)\le m w(x)\le V(0),
\]
where
\[
1.12<V(0)=m w(0)=(a/\pi)\log5000<1.13.
\]
Consequently, by~\eqref{q-support}, the function
\[
F=\mathbf1_\Omega*\mathbf1_\Omega+\eta(Q-V)
+\frac38\,\eta^2\psi_\varepsilon*\psi_\varepsilon
\]
is continuous and supported in $P$. Let us verify that $F\ge0$.
If $x\in(1-\varepsilon)P$, then $\Omega\cap(x-\Omega)$ contains
$x/2+\varepsilon\Omega$. Since $Q\ge q*\psi_\varepsilon\ge-7/4$, we obtain
$F(x)\ge m\varepsilon^2-3\eta>0$.
In the remaining part of $P$, we write $x=(1-d)n+y\tau$, $0\le d\le\varepsilon$.
Here $V(x)=0$, and it suffices to consider $|y|\le3\varepsilon$.
The intersection $\Omega\cap(x-\Omega)$ contains a rectangle with side
lengths $d$ and $a-|y|$, since
$[0,1/2]n+[-a/2,a/2]\tau\subset\Omega$. Hence, by~\eqref{edge-est},
$F(x)\ge d(a-3\varepsilon)-2\eta d/\varepsilon\ge0$.

Finally, $\widehat q(0)=-m$ and $L(0)=-4(1+a^2)$, so that
$\widehat F(0)\ge m^2-m\eta$. By~\eqref{kernel} and~\eqref{q-support},
\[
0<F(0)=m-\eta\Bigl(V(0)-\frac1{16}\,\|\psi\|_2^2\Bigr)<m.
\]
The function $f=F/F(0)$ is positive definite, since $\widehat F\ge0$.
Moreover,
\[
\int_{\mathbb{R}^2}f-m
=\frac{\widehat F(0)-mF(0)}{F(0)}
>\frac{m\eta}{F(0)}\Bigl(1.12-1-\frac{1.01}{16}\Bigr)>10^{-11}.
\]
If $\operatorname{supp} f\subset\operatorname{int} P$ is required, it suffices to
replace $f(x)$ by $f(x/t)$ for $t<1$ sufficiently close to one.
This proves the theorem. \qed

\begin{remark}
We note without proof that strict inequality in~\eqref{lower} holds
for all convex polygons $K=-K$ with eight or more vertices.
\end{remark}

\subsection*{Acknowledgments}
The main result was obtained with the assistance of ChatGPT (GPT-6.3 Astra).
The author has verified the proof and takes full responsibility for its correctness.

\end{document}